\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\deficit}{\mathcal D}
\newcommand{\trans}{\mathsf{T}}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[1]

\title{Quantitative square optimality for the first eigenvalue\\
of a clamped parallelogram}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\Lambda$ denote the first eigenvalue of the clamped biharmonic
operator and let $Q$ be the unit square. For every parallelogram $P$ of
area one with adjacent side lengths $a,b$, we prove
\[
  \Lambda(P)-\Lambda(Q)\ge 8\big[(a^2+b^2)^2-4\big].
\]
This gives a unique minimizer up to isometries, quadratic stability under
stretch and shear near the square, and fourth-order growth in the longest
side length. In particular it settles the minimization problem for
rectangles. The proof is computer-assisted. Near the square we separate
the two deformations by reflection symmetry and use a harmonic polynomial
to control the shear term. Slicing handles large deformations. Fourier
constraints from both clamped traces reduce the estimates at the square
and in the intermediate region to positivity of 63 integer matrices of
order 25. We include the full verification code.
\end{abstract}



\section{Introduction}

For a bounded open set $\Omega\subset\R^2$, put
\[
 H^2_0(\Omega)=\overline{C^\infty_c(\Omega)}^{\,H^2(\Omega)},\qquad
 \Lambda(\Omega)=\inf_{0\ne u\in H^2_0(\Omega)}
 \frac{\int_\Omega |\Delta u|^2}{\int_\Omega |u|^2}.
\]
This is the first eigenvalue of the biharmonic operator with clamped
boundary conditions. The planar Rayleigh conjecture, proved by
Nadirashvili \cite{Nadirashvili} and Ashbaugh and Benguria
\cite{AshbaughBenguria}, identifies the disk as the minimizer at fixed
area. Within the class of rectangles the natural candidate is the square.
Even on a rectangle, however, the Dirichlet sine products fail the normal
derivative condition. The usual separation of variables argument for the
first Dirichlet eigenvalue of the Laplacian therefore leaves the plate
problem open.

Owen \cite{Owen} obtained asymptotic estimates for the first eigenvalue
on long rectangles. Buoso and Freitas \cite[Theorem~A]{BuosoFreitas}
proved existence of a minimizing rectangle of given area and bounded the
ratio of its longer side to its shorter side by $1.066459$. The question
of square optimality for the clamped plate is also raised by
Krej\v{c}i\v{r}\'{\i}k, Lotoreichik and Sannipoli
\cite[Introduction]{KLS} in their study of Dirac operators on rectangles.
We resolve this question for the clamped plate within the larger family
of parallelograms.

Write $Q=(-1/2,1/2)^2$ and $\lambda=\Lambda(Q)$. For an open
parallelogram $P$ of area one with adjacent side lengths $a,b$, define
\[
 \deficit(P)=(a^2+b^2)^2-4.
\]

\begin{theorem}\label{thm:main}
Every parallelogram $P$ of area one satisfies
\begin{equation}\label{eq:main}
 \Lambda(P)-\Lambda(Q)\ge 8\big[(a^2+b^2)^2-4\big].
\end{equation}
In particular, the square uniquely minimizes $\Lambda$ among such
parallelograms, up to isometries.
\end{theorem}

If $\theta\in(0,\pi)$ is the angle between the adjacent sides, then
$ab\sin\theta=1$ gives the identity
\begin{equation}\label{eq:geometric}
 \deficit(P)=(a^2-b^2)^2+4\cot^2\theta.
\end{equation}
Thus the lower bound measures both the difference in side lengths and
the deviation from a right angle. In particular, for the unit-area
rectangle $R_r$ with aspect ratio $r\ge 1$ it reads
\[
 \Lambda(R_r)-\lambda\ge 8(r-r^{-1})^2.
\]

The complementary estimate
\begin{equation}\label{eq:upper}
 \Lambda(P)-\lambda\le \tfrac{\lambda}{2}\deficit(P)
\end{equation}
is a special case of the affine plate bound of Siudeja \cite[Theorem~1.2]{Siudeja}.
Indeed, the symmetry group of the square acts irreducibly on $\R^2$.
For $P=TQ$ up to translation, the factor multiplying the first
eigenvalue at zero tension in that bound is
$\tfrac12\operatorname{tr}((T^{\trans} T)^{-2})$.
Since $|\det T|=1$ and $\operatorname{tr}(T^{\trans} T)=a^2+b^2$,
this is $1+\deficit(P)/2$. We also recover
\eqref{eq:upper} directly from the square eigenfunction below.

\begin{corollary}
Near the square, $\Lambda(P)-\lambda$ is bounded above and below by
positive constant multiples of
$(a-b)^2+(\theta-\pi/2)^2$. As $L=\max(a,b)$ tends to infinity,
$\Lambda(P)-\lambda$ is bounded above and below by positive constant
multiples of $L^4$, uniformly in the angle.
\end{corollary}

\begin{proof}
Use \eqref{eq:main} and \eqref{eq:upper}. In \eqref{eq:geometric},
$a+b$ tends to $2$ and $\cot\theta$ has a simple zero at $\pi/2$.
For the second assertion use $L^4\le(a^2+b^2)^2\le4L^4$.
\end{proof}

\subsection*{Outline of the proof}
An affine change of variables turns the shape problem into a family of
quadratic forms on the square with two parameters. Slicing first removes
the range $L^2\ge 1.28$. For the remaining shapes we need a lower bound
that agrees with the exact square eigenvalue at the origin. A fixed
numerical enclosure of that eigenvalue loses precision on the scale of
the desired deficit as the parameters tend to zero.

Section~\ref{sec:grid} treats points away from the origin by interpolation
on a mesh whose spacing increases with distance from the origin.
Section~\ref{sec:local} keeps the exact eigenvalue in the local comparison.
Stretch and shear couple the first eigenfunction to different reflection
subspaces. For shear the decisive improvement comes from removing the
component of the mixed derivative of the eigenfunction along $XY$, a
harmonic function orthogonal to the Laplacian of every clamped test
function. In Section~\ref{sec:certificate} we bound the energy of the
exterior Fourier coefficients in terms of two moments on each of ten
lines. The resulting matrix inequalities constitute the computer-assisted
part of the proof.

All terminating decimals in the proof denote rational numbers. Unmarked
norms and inner products are in $L^2$ on the domain in question. Real
functions suffice in the variational problems, since energy and mass
split over real and imaginary parts.

\section{Reduction to a bounded set of parameters}\label{sec:reduction}

\subsection{Beam estimates and slicing}

We use $\pi>3.14159$, hence $\pi^4>97$ and $(2\pi)^4>1558.54$.
For example, the tangent addition formula gives
$\pi/4=4\arctan(1/5)-\arctan(1/239)$. A lower bound follows by
taking four terms of the alternating series for the first arctangent
and one for the second.

\begin{lemma}\label{lem:beam}
For $f\in H^2_0(0,\ell)$ one has
$\norm{f''}^2\ge 500\ell^{-4}\norm f^2$. If $f$ is odd about the
midpoint of the interval, the constant $500$ can be replaced by $3700$.
\end{lemma}

\begin{proof}
It suffices to take $\ell=1$. Let $c_n$ be the Fourier coefficients in
the basis $e^{2\pi i n t}$. Periodizing compactly supported smooth
approximants gives Parseval's identity for the derivatives on the circle
and the trace relations
\[
 \sum_{n\in\Z} c_n=0,\qquad \sum_{n\in\Z} n c_n=0.
\]
Both series converge absolutely and depend continuously on $f$ in
$H^2_0$ by Cauchy--Schwarz with weights $1+n^4$.

We use the rational estimates
\begin{align*}
 2\sum_{n=1}^{8}\frac{1}{1558n^4-500}+\frac{2}{4500\cdot8^3}
 &<\frac{1}{500},\\
 \sum_{n=2}^{8}\frac{n^2}{1558n^4-3700}+\frac{1}{1500\cdot8}
 &<\frac{1}{3700-1558}.
\end{align*}
They follow by clearing denominators. The last summand on each left
side bounds the corresponding infinite tail, since
$1558n^4-3700\ge1500n^4$ for $n>8$ and we may integrate the decreasing
powers from $8$ to infinity. Applying weighted Cauchy--Schwarz to
$c_0=-\sum_{n\ne0}c_n$ gives
\[
 500|c_0|^2\le\sum_{n\ne0}(1558n^4-500)|c_n|^2.
\]
Parseval now gives the first assertion. In the odd case
$c_{-n}=-c_n$, so $c_0=0$ and $c_1=-\sum_{n\ge2}n c_n$.
The second estimate similarly gives
\[
 (3700-1558)|c_1|^2\le\sum_{n\ge2}(1558n^4-3700)|c_n|^2.
\]
Doubling this inequality accounts for the negative frequencies and
proves the second assertion.
\end{proof}

In any orthonormal coordinates $X,Y$, two integrations by parts give
$\ip{u_{XX}}{u_{YY}}=\norm{u_{XY}}^2$ for clamped functions. Thus
\begin{equation}\label{eq:hessian}
 \norm{\Delta u}^2=\norm{u_{XX}}^2+\norm{u_{YY}}^2+2\norm{u_{XY}}^2.
\end{equation}
Here and below we may first integrate by parts and slice on
$C^\infty_c$ and then pass to the limit by density.

\begin{lemma}\label{lem:slice}
Let $L=\max(a,b)$ and $p=L^2$. Then $p\ge1$ and
\begin{equation}\label{eq:slice}
 \Lambda(P)\ge 500(p^2+p^{-2})+194.
\end{equation}
\end{lemma}

\begin{proof}
The area condition gives $1\le ab\le L^2$. Take the $X$-axis parallel
to a longest side. The nonempty horizontal sections have length $L$,
and the vertical sections have length at most the strip height $L^{-1}$.
Lemma~\ref{lem:beam} on these sections gives
\[
 \norm{u_{XX}}^2+\norm{u_{YY}}^2\ge500(L^{-4}+L^4)\norm u^2.
\]
The interval Dirichlet inequality
$\norm{g'}^2\ge(\pi/\ell)^2\norm g^2$ for $g\in H^1_0(0,\ell)$
follows from the sine expansion. Apply it vertically to $u_X$ and
horizontally to $u$ to obtain
\[
 \norm{u_{XY}}^2\ge\pi^2L^2\norm{u_X}^2\ge\pi^4\norm u^2.
\]
Now use \eqref{eq:hessian}.
\end{proof}

\subsection{Forms on the square}

After translation, write $P=TQ$, where the columns of $T$ are adjacent
side vectors and $|\det T|=1$. Composition with $T$ maps $H^2_0(P)$
isomorphically onto $H^2_0(Q)$ by density and preserves $L^2$ mass.
The Laplacian pulls back to $G:D^2u=\sum_{i,j}G_{ij}\partial_{ij}u$
with $G=(T^{\trans} T)^{-1}$. Since $\det G=1$, the diagonal entries of
$G$ are the squared side lengths in reverse order. Exchanging and
reversing axes of $Q$ as necessary, we can write
\begin{equation}\label{eq:G}
 G=\begin{pmatrix}p&s\\s&q\end{pmatrix}
  =\delta^{-1/2}\begin{pmatrix}1+x&y\\y&1-x\end{pmatrix},
 \qquad p\ge q,\quad s\ge0,\quad pq-s^2=1,
\end{equation}
where $p=L^2$ as before and
\[
 x=\frac{p-q}{p+q},\qquad y=\frac{2s}{p+q},\qquad
 z=(x,y),\quad \rho=|z|,\quad \delta=1-\rho^2=\frac{4}{(p+q)^2}.
\]
In square coordinates $X,Y$ put
\[
 Du=u_{XX}-u_{YY},\qquad Su=2u_{XY},\qquad B_z=xD+yS,
 \qquad F_z(u)=\norm{\Delta u+B_z u}^2.
\]
Equation~\eqref{eq:hessian} yields
$\norm{Du}^2+\norm{Su}^2=F_0(u)$. Consequently
\begin{equation}\label{eq:basic}
 \norm{B_z u}\le\rho\sqrt{F_0(u)},\qquad
 F_z(u)\ge(1-\rho)^2 F_0(u)
\end{equation}
by Cauchy--Schwarz and the reverse triangle inequality. Since
\[
 \Lambda(P)=\delta^{-1}\inf_{0\ne u\in H^2_0(Q)}
 \frac{F_z(u)}{\norm u^2},\qquad
 \deficit(P)=(p+q)^2-4=\frac{4\rho^2}{\delta},
\]
the desired lower bound is equivalent to
\begin{equation}\label{eq:goal}
 F_z(u)\ge M_z\norm u^2\quad (u\in H^2_0(Q)),\qquad
 M_z=\lambda\delta+32\rho^2.
\end{equation}

\subsection{Polynomial tests and the parameter range}

We will use $1294\le\lambda<1295$. Much finer enclosures are known
from the work of Wieners \cite[Table~4]{Wieners}, cf.\
\cite[Lemma~3.1]{BuosoFreitas}. For completeness, we derive the upper
bound here and obtain the lower bound in the same computation as the
other Fourier estimates.

Put $U=1/4-X^2$ and $V=1/4-Y^2$. The monomials $U^iV^j$ with
$i,j\ge2$ belong to $H^2_0(Q)$. Indeed, cut off in strips of width
$\epsilon$ at the four sides, using one-dimensional factors whose
derivatives of orders $k=1,2$ are $O(\epsilon^{-k})$. Quadratic
vanishing in the corresponding variable keeps the error derivatives
through order two bounded on strips of vanishing area. We use the tests
\[
 h=630U^2V^2,\qquad v=\sum_{i,j=2}^4 A_{ij}U^iV^j,\qquad
 (A_{ij})_{i,j=2}^4=
 \begin{pmatrix}1&72&-134\\72&-594&1170\\-134&1170&-2428\end{pmatrix}.
\]
The elementary formulas
\[
 \int_{-1/2}^{1/2} U^i\dd X=\frac{(i!)^2}{(2i+1)!},\qquad
 (U^i)''=i(i-1)U^{i-2}-2i(2i-1)U^{i-1}
 \quad(i\ge2)
\]
and their counterparts for $V$ give
\begin{align}
 \norm h^2&=1,\qquad \int_Q h=0.7,\qquad F_0(h)=1296,
 \label{eq:h}\\
 \norm v^2&=\frac{175786943}{670166897400},\qquad
 F_0(v)=\frac{355048756}{1045269225}.
 \label{eq:v}
\end{align}
In particular $\lambda\le F_0(v)/\norm v^2<1295$.

For $p\ge1.28$ the bound \eqref{eq:slice} of Lemma~\ref{lem:slice} exceeds
$1295+32(p^2-1)$. The difference is positive at $1.28$ and its
derivative is $2p(468-500p^{-4})>0$ thereafter. Since $p+q\le2p$,
this proves \eqref{eq:main} in that range. Otherwise
$p^{-1}\le q\le p<1.28$ and $\delta\ge p^{-2}$ imply
\[
 0\le x\le\frac{p^2-1}{p^2+1}<\frac14,\qquad
 0\le y\le\sqrt{1-p^{-2}}<\frac58.
\]
It remains to prove \eqref{eq:goal} throughout
$\cR=[0,1/4]\times[0,5/8]$, where $\rho\le\sqrt{29}/8<0.675$.

\section{Interpolation from finitely many lower bounds}\label{sec:grid}

We use a coarser mesh farther from the square. In units of $1/64$,
the rectangle $\cR$ is $[0,16]\times[0,40]$. For
$h_0\in\{1,2,4,8\}$ take the closed cells of side $h_0$ contained in
this rectangle with lower left corner $(i,j)$, where $i,j$ are multiples
of $h_0$ and
\begin{equation}\label{eq:cells}
 2h_0\le\max(i,j),\qquad
 \max(i,j)<4h_0\ \text{ or }\ h_0=8.
\end{equation}
The first three scales tile the successive regions between maximum
coordinates $2,4,8,16$. The last scale covers the region from $16$
to $40$. Thus the union covers $\max(64x,64y)\ge2$ in $\cR$, with
overlap allowed on boundaries. Write $\cV$ for the set of vertices in
the original $(x,y)$ coordinates.

\begin{proposition}[Fourier bounds]\label{prop:finite}
For every $u\in H^2_0(Q)$,
\begin{align}
 F_0(u)&\ge1294\norm u^2,\label{eq:zero}\\
 F_\zeta(u)&\ge(1295-895|\zeta|^2)\norm u^2
       \qquad(\zeta\in\cV).\label{eq:nodes}
\end{align}
\end{proposition}

We prove Proposition~\ref{prop:finite} in Section~\ref{sec:certificate}.
At each vertex $\zeta$, the bound in \eqref{eq:nodes} exceeds
$1295(1-|\zeta|^2)+32|\zeta|^2$ by $368|\zeta|^2$. We first show
that this margin covers the interpolation error.

\begin{lemma}\label{lem:away}
Assuming \eqref{eq:nodes}, inequality \eqref{eq:goal} holds for
$z\in\cR$ with $\max(64x,64y)\ge2$.
\end{lemma}

\begin{proof}
Fix a cell containing $z$, of actual side length $\eta=h_0/64$.
Select a random vertex $\zeta$ by choosing endpoints independently in
the two coordinates with means $x$ and $y$. Each coordinate variance
is at most $\eta^2/4$. The cross term in the variance vanishes, and
\eqref{eq:basic} gives
\begin{align*}
 \E F_\zeta(u)
 &=F_z(u)+\operatorname{Var}(\zeta_1)\norm{Du}^2
             +\operatorname{Var}(\zeta_2)\norm{Su}^2\\
 &\le F_z(u)+\tfrac14\eta^2 F_0(u)
 \le \left(1+\frac{\eta^2}{4(1-\rho)^2}\right)F_z(u).
\end{align*}
On the other hand, $\E|\zeta|^2\le\rho^2+\eta^2/2$, so
\eqref{eq:nodes} yields
\[
 \E F_\zeta(u)\ge
 \left(1295-895\rho^2-\tfrac{895}{2}\eta^2\right)\norm u^2.
\]
We have $M_z\le1295-1263\rho^2$ since $\lambda<1295$. Comparing
the last two bounds, we obtain $F_z(u)\ge(1295-1263\rho^2)\norm u^2$
provided
\begin{equation}\label{eq:loss}
 \frac{\eta^2}{\rho^2}
 \left(\frac{895}{2}+\frac{1295}{4(1-\rho)^2}\right)\le1263-895=368.
\end{equation}
For $\rho\le0.42$, \eqref{eq:cells} gives $\eta/\rho\le1/2$.
With $1-\rho\ge0.58$ the left side of \eqref{eq:loss} is less than $353$.
For $\rho>0.42$ use $\eta\le1/8$ and $1-\rho>0.325$ to bound it
by a number less than $312$.
\end{proof}

The remaining square $\max(x,y)\le2/64$ lies in the disk
$\rho\le0.045$. We treat this entire disk within $\cR$ next.

\section{The local comparison}\label{sec:local}

In this section we use only the origin estimate \eqref{eq:zero} from
Proposition~\ref{prop:finite}. Together with the polynomial test
\eqref{eq:v} it gives
\begin{equation}\label{eq:lambda}
 1294\le\lambda<1295.
\end{equation}

\subsection{Symmetry and spectral gaps}

\begin{lemma}\label{lem:gaps}
The first eigenspace on $Q$ is one-dimensional. A real normalized
first eigenfunction $\phi$ is even in each coordinate and invariant
under exchange of coordinates. For $w\in H^2_0(Q)$ orthogonal to
$\phi$ we have
\begin{equation}\label{eq:gaps}
 F_0(w)\ge g\norm w^2,\qquad
 g=\begin{cases}
 2425 & \text{without a parity restriction},\\
 9700 & \text{if $w$ is even in both coordinates},\\
 10504 & \text{if $w$ is odd in both coordinates}.
 \end{cases}
\end{equation}
The sign of $\phi$ can be chosen so that $m_0=\int_Q\phi>0.68$.
\end{lemma}

\begin{proof}
Equation~\eqref{eq:hessian} and the interval Dirichlet inequalities
control the $H^2$ norm on $H^2_0(Q)$ by $\norm{\Delta u}$. A normalized
minimizing sequence therefore has a weakly convergent subsequence in
$H^2_0(Q)$ converging strongly in $L^2(Q)$ by compactness. Weak lower
semicontinuity yields a minimizer $\phi$, and first variation gives
\begin{equation}\label{eq:variation}
 \ip{\Delta\phi}{\Delta w}=\lambda\ip{\phi}{w}
 \qquad(w\in H^2_0(Q)).
\end{equation}

Let $d_{ij}$ be the coefficients of $w$ in the orthonormal Dirichlet
basis $e_i(X)e_j(Y)$, with $e_i(t)=\sqrt2\sin(i\pi(t+1/2))$,
$i\ge1$. Integrating by parts and applying Parseval gives
\begin{equation}\label{eq:sines}
 F_0(w)=\pi^4\sum_{i,j\ge1}(i^2+j^2)^2|d_{ij}|^2,\qquad
 \norm{w_{XY}}^2=\pi^4\sum_{i,j\ge1}i^2j^2|d_{ij}|^2.
\end{equation}
The second identity follows by subtracting the pure derivative terms
in \eqref{eq:hessian}. With $d_{11}=0$ the quotient is at least
$25\pi^4>2425$. If $w$ is also even in each coordinate, only odd
indices occur and the bound improves to $100\pi^4>9700$.

In particular $\phi$ has a nonzero first sine coefficient. Two
independent first eigenfunctions would yield a nonzero linear
combination with first coefficient zero and quotient $\lambda$,
by \eqref{eq:variation}. This proves simplicity. Reflections in either
midline and exchange of coordinates preserve both the energy and the
first coefficient, so they fix $\phi$. If $0\ne w\perp\phi$ had
quotient below $2425$, every nonzero vector in
$\operatorname{span}\{\phi,w\}$ would have quotient below $2425$
by \eqref{eq:variation}. This span contains a nonzero vector with
$d_{11}=0$, a contradiction. The same argument in the even subspace
gives the second bound in \eqref{eq:gaps}.

For $w$ odd in both variables, Lemma~\ref{lem:beam} applied in each
direction gives
$\norm{w_{XX}}^2+\norm{w_{YY}}^2\ge7400\norm w^2$.
One may preserve parity in the smooth approximation by projecting
onto the odd subspace in each variable. Both indices in
\eqref{eq:sines} are even, so $\norm{w_{XY}}^2\ge16\pi^4\norm w^2$.
Now $7400+32\pi^4>10504$ proves the third bound.

Finally, choose the sign so that $\alpha=\ip h\phi\ge0$. Since
$h-\alpha\phi$ is even in both variables and orthogonal to $\phi$,
\eqref{eq:h} and \eqref{eq:variation} imply
\[
 1296\ge\lambda+(9700-\lambda)(1-\alpha^2),\qquad
 1-\alpha^2\le\frac{2}{8405}<\frac{1}{60^2}.
\]
Thus $\alpha>0.999$. Using $\norm{\phi-\alpha h}^2=1-\alpha^2$
and $|Q|=1$, we obtain
\begin{equation}\label{eq:mean}
 m_0=\int_Q\phi\ge0.7\alpha-\sqrt{1-\alpha^2}>0.68.
 \qedhere
\end{equation}
\end{proof}

\subsection{Stretch and shear terms}

Set $C=\norm{\phi_{XY}}^2$. The mixed derivative identity in
\eqref{eq:sines} and the two beam estimates for the pure derivatives
give
\begin{equation}\label{eq:C}
 97\le C\le(\lambda-1000)/2\le147.5.
\end{equation}
The three functions $\Delta\phi,D\phi,S\phi$ are pairwise orthogonal.
Indeed, the first two are even in both variables and have opposite
symmetry under exchange, whereas the third is odd in both. Hence
\begin{equation}\label{eq:Fphi}
 F_z(\phi)=\lambda+x^2(\lambda-4C)+4y^2 C.
\end{equation}

For $w\perp\phi$ decompose $w=w_e+w_o+w_m$, where the first part
is even in both variables, the second is odd in both and the third
is the sum of the two mixed parities. The reflection projections
preserve $H^2_0(Q)$ and commute with $\Delta$. The components are
therefore mutually orthogonal both in $L^2$ and for the form $F_0$,
and each is orthogonal to $\phi$. Put $E_j=F_0(w_j)$ for $j=e,o,m$.

\begin{lemma}\label{lem:couplings}
With this notation,
\begin{align}
 |\ip{D\phi}{\Delta w}|&\le\sqrt{101 E_e},\label{eq:stretch}\\
 |\ip{S\phi}{\Delta w}|&\le2\sqrt{(C-66.5)E_o}.\label{eq:shear}
\end{align}
\end{lemma}

\begin{proof}
For $T=X,Y$ introduce the positive semidefinite forms
\[
 A_T(f,g)=\ip{f_{TT}}{g_{TT}}-500\ip f g
\]
on $H^2_0(Q)$, using Lemma~\ref{lem:beam}. The mixed terms in
$\ip{D\phi}{\Delta w_e}$ cancel by integration by parts. Applying
Cauchy--Schwarz first in each form and then to the two summands gives
\begin{align*}
 |\ip{D\phi}{\Delta w}|
 &=|A_X(\phi,w_e)-A_Y(\phi,w_e)|\\
 &\le\Big(\sum_{T=X,Y} A_T(\phi,\phi)\Big)^{1/2}
      \Big(\sum_{T=X,Y} A_T(w_e,w_e)\Big)^{1/2}\\
 &\le\sqrt{(\lambda-2C-1000)E_e}.
\end{align*}
This proves \eqref{eq:stretch} by \eqref{eq:lambda} and \eqref{eq:C}.

For the other term, $\Delta w_o$ is orthogonal to the harmonic
polynomial $XY$ by clamped density. Two more integrations by parts give
$\ip{XY}{\phi_{XY}}=m_0$, while $\norm{XY}^2=1/144$.
Subtracting the orthogonal projection onto $XY$ yields
\begin{align*}
 |\ip{S\phi}{\Delta w}|
 &=2|\ip{\phi_{XY}-144m_0XY}{\Delta w_o}|\\
 &\le2\sqrt{(C-144m_0^2)E_o}.
\end{align*}
Since $144m_0^2>66.5$ by \eqref{eq:mean}, this gives \eqref{eq:shear}.
\end{proof}

\subsection{Completion of squares}

\begin{proposition}\label{prop:local}
Assuming \eqref{eq:zero}, inequality \eqref{eq:goal} holds for
$z\in\cR$ with $\rho\le0.045$.
\end{proposition}

\begin{proof}
Write $u=t\phi+w$ with $w\perp\phi$. Integration by parts on smooth
approximants gives $\ip{\Delta\phi}{B_z w}=\ip{B_z\phi}{\Delta w}$.
Using \eqref{eq:variation}, we obtain
\begin{align}
 F_z(u)-M_z\norm u^2
 &=t^2\big(F_z(\phi)-M_z\big)+F_z(w)-M_z\norm w^2\notag\\
 &\quad+4t\ip{B_z\phi}{\Delta w}+2t\ip{B_z\phi}{B_z w}.
 \label{eq:expand}
\end{align}
The last term is quadratic in $z$. By \eqref{eq:basic} and Young's
inequality,
\begin{align*}
 2|t\ip{B_z\phi}{B_z w}|
 &\le0.03F_0(w)+\frac{\lambda\rho^4}{0.03}t^2\\
 &\le0.03F_0(w)+88\rho^2 t^2,
\end{align*}
since $1295(0.045)^2/0.03<88$. As $(1-\rho)^2\ge0.91$ and
$M_z\le1295$, Lemma~\ref{lem:gaps} gives
\begin{align*}
 F_z(w)-M_z\norm w^2-0.03 F_0(w)
 &\ge0.88 F_0(w)-1295\norm w^2\\
 &\ge0.74 E_e+0.75 E_o+0.34 E_m.
\end{align*}
Indeed, $0.88-1295/g$ exceeds the respective coefficients for
$g=9700,10504,2425$.

By Lemma~\ref{lem:couplings} the remaining cross term satisfies
\[
 4|t\ip{B_z\phi}{\Delta w}|
 \le4|tx|\sqrt{101 E_e}+8|ty|\sqrt{(C-66.5)E_o}.
\]
Minimize the resulting quadratics in $\sqrt{E_e}$ and $\sqrt{E_o}$
using $\beta r^2-dr\ge-d^2/(4\beta)$ for $\beta>0$.
Inserting \eqref{eq:Fphi} into \eqref{eq:expand}, we find
\begin{align*}
 F_z(u)-M_z\norm u^2
 &\ge 0.34 E_m\\
 &\quad+t^2x^2\left(2\lambda-4C-120-\frac{404}{0.74}\right)\\
 &\quad+t^2y^2\left(\lambda+4C-120-\frac{16(C-66.5)}{0.75}\right).
\end{align*}
Here $120=32+88$. Both parentheses decrease with $C$ and increase
with $\lambda$. At $C=147.5$ and $\lambda=1294$ the first is greater
than $1300$ and the second equals $36$. In particular the subtraction
of $66.5$ in \eqref{eq:shear} is essential for this estimate, since
omitting it would decrease the second coefficient by $16(66.5)/0.75$.
This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:finite}]
Section~\ref{sec:reduction} gives the lower bound for $L^2\ge1.28$
and reduces the other cases to \eqref{eq:goal} on $\cR$.
Lemma~\ref{lem:away} and Proposition~\ref{prop:local} cover $\cR$
since $2\sqrt2/64<0.045$. By \eqref{eq:geometric} the deficit vanishes
precisely when $a=b$ and $\theta=\pi/2$, which proves uniqueness.

For the direct proof of \eqref{eq:upper}, take $\phi$ as trial function
for any $P$. The orthogonality in \eqref{eq:Fphi} and \eqref{eq:basic}
give $F_z(\phi)=\lambda+\norm{B_z\phi}^2\le\lambda(1+\rho^2)$.
Consequently
\[
 \Lambda(P)-\lambda\le\frac{2\lambda\rho^2}{\delta}
 =\frac{\lambda}{2}\deficit(P).
 \qedhere
\]
\end{proof}

\section{Fourier lower bounds and the integer certificate}\label{sec:certificate}

We now prove Proposition~\ref{prop:finite}. Fix $z=(x,y)\in\cV\cup\{0\}$
and put
\[
 \mu=\begin{cases}
 1294 & \text{if }z=0,\\
 1295-895\rho^2 & \text{if }z\in\cV.
 \end{cases}
\]
The key to a lower bound is to retain a cost for the high frequencies
required by the clamped boundary conditions. We do this separately
on rows and columns of the Fourier array.

\subsection{Boundary moments}

Use the orthonormal Fourier basis
\[
 \exp\big(2\pi i[n(X+1/2)+m(Y+1/2)]\big),\qquad (n,m)\in\Z^2,
\]
and write $c_{nm}$ for the coefficients of $u\in H^2_0(Q)$. As in
Lemma~\ref{lem:beam}, periodization of compactly supported approximants
converges in $H^2$ on the torus. The trace conditions give
\begin{equation}\label{eq:moments}
 \begin{aligned}
 \sum_n c_{nm}=\sum_n n c_{nm}&=0 &&(m\in\Z),\\
 \sum_m c_{nm}=\sum_m m c_{nm}&=0 &&(n\in\Z).
 \end{aligned}
\end{equation}
For a smooth approximant the first pair consists of the $m$th
Fourier coefficients of the value and, up to a constant, the normal
derivative on the edge $X=-1/2$. The other pair comes from $Y=-1/2$.
For each fixed line the sums are absolutely convergent and continuous
in $H^2$ by the same weighted Cauchy--Schwarz estimate as in one
dimension.

Define the symbol and weights
\[
 \sigma_{nm}=(1+x)n^2+(1-x)m^2+2ynm,\qquad
 w_{nm}=1558.54\,\sigma_{nm}^2-\mu.
\]
Since $(2\pi)^4>1558.54$, Parseval gives
\begin{equation}\label{eq:parseval}
 F_z(u)-\mu\norm u^2\ge\sum_{n,m\in\Z} w_{nm}|c_{nm}|^2.
\end{equation}
Let $I=\{-2,-1,0,1,2\}$. Every weight outside $I^2$ is positive.
Indeed $\sigma_{nm}\ge(1-\rho)(n^2+m^2)$ by \eqref{eq:G}, and
$1558(0.325)^2\cdot81>1295$. Discard the terms with \emph{both}
indices outside $I$. The other exterior positions form ten disjoint
sets, the two ends of each of five rows and five columns.

On a row with fixed $m\in I$, write $c_n=c_{nm}$, $w_n=w_{nm}$.
On a column with fixed first index $m\in I$, use $c_n=c_{mn}$,
$w_n=w_{mn}$. In either case let
\[
 b_n=(1,n)^{\trans},\qquad
 \gamma=\sum_{n\in I} b_n c_n,\qquad
 R=\sum_{n\notin I}\frac{b_n b_n^{\trans}}{w_n}.
\]
The matrix series converges since $w_n$ grows as $n^4$, and $R$ is
positive definite since $b_3,b_{-3}$ span $\R^2$. By \eqref{eq:moments},
$\sum_{n\notin I}b_n c_n=-\gamma$. Thus for any $d\in\mathbb C^2$,
\[
 |d^*\gamma|^2\le(d^*Rd)\sum_{n\notin I}w_n|c_n|^2.
\]
Taking $d=R^{-1}\gamma$, with the zero case immediate, gives
\begin{equation}\label{eq:line}
 \sum_{n\notin I}w_n|c_n|^2\ge \gamma^*R^{-1}\gamma.
\end{equation}
The ten exterior sums on the left are disjoint, so all ten lower
bounds can be added even though the central coefficients enter both
a row and a column.

\subsection{Integer bounds in the matrix order}

Write $A\preceq B$ if $B-A$ is positive semidefinite. We replace
each infinite matrix sum $R$ by an upper bound and then bound the
inverse from below. Set
\[
 N=128,\qquad J=10^{18}.
\]
On either type of line, for $|n|>N$ the symbol is bounded below by
$0.75n^2-2.5|n|$, since the fixed index has modulus at most $2$.
Consequently $w_n\ge700n^4$ by
\[
 1558(0.75-2.5/128)^2-1295/128^4>700.
\]
Majorizing both signs by the same reciprocal weight cancels the
off-diagonal entries in the sum of the two majorants. Integrating
$t^{-4}$ and $t^{-2}$ from $N$ to infinity now gives
\begin{align}
 JR&\preceq A=\begin{pmatrix}v&t\\t&d\end{pmatrix},\notag\\
 A&=\begin{pmatrix}
 \lceil 2J/(2100N^3)\rceil&0\\
 0&\lceil 2J/(700N)\rceil
 \end{pmatrix}
 +\sum_{2<|n|\le N}\left\lceil\frac{J}{w_n}\right\rceil b_n b_n^{\trans}.
 \label{eq:A}
\end{align}
Each ceiling in the sum increases the coefficient of a positive
semidefinite matrix, so this rounding preserves the inequality.

Inversion reverses the positive definite order, as is seen by
conjugating by a positive square root and diagonalizing. In particular
$J^2 A^{-1}\preceq JR^{-1}$. With $\kappa=vd-t^2$, put
\begin{equation}\label{eq:B}
 B=\begin{pmatrix}
 \lfloor J^2 d/\kappa\rfloor-1 & \lfloor-J^2 t/\kappa\rfloor\\
 \lfloor-J^2 t/\kappa\rfloor & \lfloor J^2 v/\kappa\rfloor-1
 \end{pmatrix}.
\end{equation}
The two diagonal entries of $J^2 A^{-1}-B$ are at least one, while
the off-diagonal entries have modulus less than one. This proves
$B\preceq J^2 A^{-1}\preceq JR^{-1}$, including when the off-diagonal
entry being rounded is negative.

Order the 25 coefficients with indices in $I^2$ lexicographically
as a vector $c^{(0)}$. For each of the ten lines $\ell$ let $P_\ell$
be the $2\times25$ matrix mapping $c^{(0)}$ to the central moment
$\gamma$ on that line. Its column at running index $n\in I$ is $b_n$,
and its columns off the line vanish. With $B_\ell$ given by
\eqref{eq:B} on that line, define the symmetric integer matrix
\begin{equation}\label{eq:matrix}
 M_0=\operatorname{diag}_{(n,m)\in I^2}\big(\lfloor Jw_{nm}\rfloor\big)
        +\sum_\ell P_\ell^{\trans} B_\ell P_\ell.
\end{equation}
Equations~\eqref{eq:parseval} and \eqref{eq:line} imply
\begin{equation}\label{eq:reduce}
 J\big(F_z(u)-\mu\norm u^2\big)\ge(c^{(0)})^*M_0c^{(0)}.
\end{equation}
This inequality holds for the full clamped space, with no truncation
assumption on $u$.

\subsection{Verification of the leading minors}

\begin{lemma}[Integer calculation]\label{lem:minors}
For each of the $63$ points of $\cV\cup\{0\}$, all $25$ leading
principal minors of $M_0$ in \eqref{eq:matrix} are positive.
\end{lemma}

\begin{proof}
Appendix~\ref{app:code} gives the complete calculation. We describe
the correspondence between the formulas and the integer operations.
If $H=64$, $i=Hx$ and $j=Hy$, the quantity $H^2\mu$ is an integer.
The numerator of $w_{nm}$ over the denominator $100H^2$ is
\[
 155854\big((H+i)n^2+(H-i)m^2+2jnm\big)^2-100H^2\mu.
\]
The function \texttt{weight} returns this numerator.
The variable \texttt{S} is the scale $J$. Integer division rounds
towards minus infinity, and \texttt{ceil\_div} implements the ceiling
by negation. For each line the entries of $A$ in \eqref{eq:A}
are accumulated in \texttt{v}, \texttt{t}, \texttt{d}. If the entries
of $B$ are $p',q',r'$ in upper triangular order, its contribution
at two positions with running indices $k,l$ is
$p'+q'(k+l)+r'kl$.

To check positivity we use fraction-free elimination
\cite{Bareiss}. Write $D_k$ for the leading principal minor of order
$k$, with $D_0=1$. After $k$ eliminations the remaining upper triangle
stores $D_k$ times the Schur complement of the leading block of order
$k$. This holds initially. If $\ell$ is the first remaining index,
the block determinant formula gives $a_{\ell\ell}=D_{k+1}$ for the
stored entries $a_{ij}$. After checking $a_{\ell\ell}>0$, the update
\[
 a_{ij}\ \longleftarrow\
 \frac{a_{\ell\ell}a_{ij}-a_{\ell i}a_{\ell j}}{D_k},
 \qquad \ell<i\le j,
\]
is precisely the next Schur complement multiplied by $D_{k+1}$.
This proves the invariant by induction. The program checks every
division for zero remainder and reads only the stored upper triangle.

The loops in the appendix enumerate \eqref{eq:cells}, check coverage
on the unit grid and evaluate each distinct vertex once. Including
the origin, the calculation completes for $42$ cells and $63$ points,
with all $1575$ pivots positive.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
By Lemma~\ref{lem:minors} and Sylvester's criterion, $M_0$ is positive
definite at each required point. Its Hermitian form is therefore
nonnegative on complex coefficient vectors. Applying \eqref{eq:reduce}
with the two choices of $\mu$ proves \eqref{eq:zero} and \eqref{eq:nodes}.
\end{proof}

\appendix
\section{Complete integer verifier}\label{app:code}

Save the following listing as \texttt{check\_main.py} and run
\texttt{python3 check\_main.py}. It uses only Python~3 integers and the
standard library. The expected output is
\begin{verbatim}
Passed 42 cells and 63 nodes including the origin.
\end{verbatim}

\begingroup
\footnotesize
\begin{verbatim}
from functools import lru_cache

H, K, N, S = 64, 2, 128, 10**18
indices = range(-K, K+1)
modes = [(i, j) for i in indices for j in indices]


def ceil_div(a, b):
    return -((-a)//b)


def certify_positive(a):
    # Each pivot is a leading principal minor.
    old = 1
    for i, row in enumerate(a):
        pivot = row[i]
        if pivot <= 0:
            raise ArithmeticError((i, pivot))
        for j in range(i+1, len(a)):
            for k in range(j, len(a)):
                a[j][k], rem = divmod(pivot*a[j][k]-row[j]*row[k], old)
                if rem:
                    raise ArithmeticError("inexact division")
        old = pivot


@lru_cache(None)
def node(x, y):
    if not (0 <= x <= 16 and 0 <= y <= 40):
        raise ValueError()
    target = 1295*H**2-895*(x*x+y*y) if x or y else 1294*H**2
    den = 100*H**2

    def weight(i, j):
        return 155854*((H+x)*i*i+(H-x)*j*j+2*y*i*j)**2-100*target

    a = [[0]*len(modes) for _ in modes]
    for b, (i, j) in enumerate(modes):
        a[b][b] = (S*weight(i, j))//den
    # Each line uses disjoint exterior coefficients.
    for axis in (0, 1):
        for m in indices:
            # S times an upper bound on the exterior Gram matrix.
            v = ceil_div(2*S, 2100*N**3)
            t = 0
            d = ceil_div(2*S, 700*N)
            for n in range(-N, N+1):
                if abs(n) <= K:
                    continue
                w = weight(n, m) if axis == 0 else weight(m, n)
                if w <= 0:
                    raise ArithmeticError()
                r = ceil_div(S*den, w)
                v += r
                t += n*r
                d += n*n*r
            det = v*d-t*t
            if det <= 0:
                raise ArithmeticError()
            # Round its rescaled inverse down in the matrix order.
            p = (S*S*d)//det-1
            q = (-S*S*t)//det
            r = (S*S*v)//det-1
            line = [(b, ij[axis]) for b, ij in enumerate(modes)
                    if ij[1-axis] == m]
            for b, i in line:
                for c, j in line:
                    a[b][c] += p+q*(i+j)+r*i*j
    try:
        certify_positive(a)
    except ArithmeticError as e:
        print("failed at", x, y)
        raise e


if __name__ == "__main__":
    node(0, 0)
    cells = 0
    covered = set()
    for h in (1, 2, 4, 8):
        for x in range(0, 16, h):
            for y in range(0, 40, h):
                if 2*h <= max(x, y) and (max(x, y) < 4*h or h == 8):
                    cells += 1
                    covered.update((i, j) for i in range(x, x+h)
                                   for j in range(y, y+h))
                    for i in (x, x+h):
                        for j in (y, y+h):
                            node(i, j)
    if covered != {(i, j) for i in range(16) for j in range(40)
                   if max(i, j) >= 2}:
        raise ArithmeticError("coverage")
    print("Passed", cells, "cells and", node.cache_info().currsize,
          "nodes including the origin.")
\end{verbatim}
\endgroup

\bibliographystyle{plain}
\bibliography{refs}
\end{document}